\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.25in,textheight=8.85in,centering,headsep=16pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs}
\DeclareFontShape{OMX}{cmex}{m}{n}{<-> cmex10}{}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<-> cmsy10}{}
\usepackage[expansion=false]{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Trees in arithmetic tensor geometry},
  pdfsubject={Mathematics},
  pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true
}
\allowdisplaybreaks[1]
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title[Trees in arithmetic tensor geometry]%
  {Trees in arithmetic tensor geometry}
\author{Kevin Cui}
\date{January 3, 2027}
\thanks{Revised from working paper P40, version 1.0 (December 27, 2026), archived at \href{https://github.com/nfz/math/tree/cb4f231/papers/atg-trees}{GitHub} (repository concept DOI \href{https://doi.org/10.5281/zenodo.25680005}{10.5281/zenodo.25680005}).}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering
  \large\bfseries\@title\par\endgroup}
\g@addto@macro\@maketitle{\vskip-13pt}
\renewcommand{\@setauthors}{\begingroup\centering\small\normalfont\authors\par\endgroup}
\makeatother
\begin{document}
\begin{abstract}
A tensor direct sum makes the choice of summand visible at every site.
We determine the asymptotic size of a label that a prescribed set of
receivers can extract from a direct sum of products of shared labels.
A single metric tree attains the optimum. More generally, the minimal
normalized prices of all shared labels in the rational modular spectrum
are exactly the subtree lengths in unit trees spanned by the receivers.
We prove modular monotonicity of the noncrossing upper quantum functionals
by constructing short integer tests and bounding intersections of
representation spaces. For $m$ receivers we also find the sharp ratio
between the best single Euclidean evaluation and the tree optimum.
In the plane it is $\csc(\pi/m)$. With unrestricted dimension it first
exceeds one hundred at $m=797$.
\end{abstract}
\maketitle
\markboth{Kevin Cui}{Trees in arithmetic tensor geometry}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\LL}{\mathcal L}
\newcommand{\T}{\mathcal T}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\hull}{\operatorname{hull}}
\newcommand{\len}{\operatorname{length}}
\newcommand{\cuts}{\mathcal B_R}
\newcommand{\act}{\Lambda}
\newcommand{\one}{\mathbf 1}

\section{Introduction}
A helper can share one of $m$ different labels, each with a different
receiver. Suppose each label takes $2^u$ values, and the choice of receiver
is itself available at all sites. What is the largest common label the
receivers can obtain by applying linear maps locally? A single use omits
$m-1$ receivers in each summand. Many uses allow the summands to be
grouped according to how often they address each receiver. The answer in
bits per use is
\[
                         \log m+u/m.
\]
The two terms record the common choice and a balanced use of all the
labels. The proof below treats arbitrary families of shared labels and
arbitrarily many helpers. All logarithms are binary except $\ln$.

Let $S$ be a finite set of at least two sites and $R\subseteq S$ a
specified set of $m\ge2$ receivers. Tensor factors at each site are
grouped into one local space. A restriction applies one linear map at
each site. Unless specified otherwise, the field is $\Q$. Write
\[
 D_e(q)=\sum_{i=1}^q\bigotimes_{s\in e} e_i^{(s)}
\]
for a shared label on $e\subseteq S$, with trivial one-dimensional
factors elsewhere. Here $|e|\ge2$, $q$ is a positive integer and
$e_i^{(s)}$ are coordinate vectors. Consider the supply
\begin{equation}\label{eq:supply}
 U=\bigoplus_{j=1}^{l}\ \bigoplus_{h=1}^{a_j}
                   \bigotimes_e D_e(q_{je}),
 \qquad l,a_j,q_{je}\ge1 .
\end{equation}
A direct sum uses disjoint coordinate blocks at \emph{every} site,
including those with trivial factors in a summand. Let $N_n$ be the
largest $N$ for which $D_R(N)$ is a restriction of $U^{\otimes n}$.
The following statement uses finite metric trees with marks indexed by
$S$. The marks may coincide or lie inside edges. We require total
length one and require the subtree spanned by $R$ to be the entire
tree. Set $w_{\T}(e)=\len(\hull_{\T} e)$.

\begin{mainthm}
The common label has limiting rate
\begin{equation}\label{eq:main}
 C_R=\lim_{n\to\infty}\frac{\log N_n}{n}
       =\min_{\T}\log\sum_{j=1}^{l} a_j
                   2^{\sum_e w_{\T}(e)\log q_{je}} .
\end{equation}
The vectors $w_{\T}$ are precisely the coordinatewise minimal normalized
shared-label prices over all points $\varphi$ with $w_\varphi(R)>0$,
both in the ordinary rational spectrum and in its modular subspace,
where the normalization assigns price one to $D_R(2)$.
\end{mainthm}

We develop the modular statement first. It requires controlling a
small entrywise error in the presence of an arbitrarily large divisible
error, as in arithmetic tensor geometry \cite{ATG}. We use the ordinary
spectrality theorem of Vrana and Zuiddam \cite{VZ} for upper quantum
functionals \cite{CVZ}. The ordinary shared-label evaluation also
appears in Zhou \cite[pp.~78--79]{Zhou}. Special cases of the main
capacity formula for direct sums were obtained in Botero et al.
\cite[Theorem~4.17]{BCF} (for four-site direct sums $\psi_{p,q}$ via
the same minimax identity) and Alman, Li and Pratt
\cite[Proposition~3.21]{ALP} (for $R=\{1,2\}$). On the tree-metric
side, Alderliefste \cite[Theorem~A]{Ald} showed that laminar
extensions yield tree metrics on wires, and Grenfell
\cite[Theorem~1.3 and \S2]{Gre} studied realizable shared-label
price profiles over arbitrary fields via half-tour bounds.
The passage to modular comparison is in Sections~\ref{sec:short} and
\ref{sec:average}. In particular, Theorem~\ref{thm:mod} establishes
modular monotonicity for arbitrary noncrossing upper quantum
functionals, covering the multi-internal-cut regime left open in the
subsequent paper of Eto \cite[Theorems~A and~C, \S9.2]{EtoMod} and
the non-tight-branch regime left open in Bronder
\cite[Theorem~5.3, Corollary~5.4, \S7]{Bro}.
The opposite inequality for the price vectors combines hypergraph
splitting \cite{BCKK} with a rational version of the distillation
argument of Vrana and Christandl \cite{VC}. We conclude with a sharp
comparison of \eqref{eq:main} to Euclidean widths, using the Gaussian
maximum theorem of Mulgund \cite{Mulgund} in unrestricted dimension.

\section{Modular comparison and integer tests}\label{sec:short}

An ordinary spectral point $\varphi$ is a function on tensors with
nonnegative real values. It is additive on direct sums, multiplicative
on tensor products, normalized by $\varphi(D_S(1))=1$, and nonincreasing
under restrictions. It vanishes at zero and takes value at least one
on any nonzero tensor, by restriction to a nonzero coordinate.

For the modular order of \cite[Definition 5.1]{ATG} one may use integral
representatives $T,U$ of rational tensors, clearing denominators.
For every $\eta>0$ and positive integer $c$, all sufficiently large $n$
must admit
\begin{equation}\label{eq:order}
 T^{\otimes n}=Z_n+G_n+E_n,\qquad
 G_n\in 2^{cn}\Z\ \text{entrywise},\qquad
 \|E_n\|_\infty\le 2^{-cn}.
\end{equation}
Here $Z_n$ is a restriction of at most $2^{\eta n}$ direct copies of
$U^{\otimes n}$. Its local maps have dyadic coefficients whose absolute
values and denominators are at most $2^{O(n)}$, with the constant
allowed to depend on $T,U,\eta,c$. We write $T\preceq_{\rm M}U$.
A modular point is an ordinary point monotone for this comparison.
In particular, a fixed modulus alone does not test \eqref{eq:order}.

Orient a family of bipartitions by taking the sides $I$ avoiding one
fixed site. The family is noncrossing if these sides form a laminar
family $\LL$, meaning that any two are nested or disjoint. Write
$V_I=\bigotimes_{i\in I}V_i$ for coordinate spaces, $D_I=\dim V_I$.
A cover with allowances $r_I$ means
\begin{equation}\label{eq:cover}
       Z\in\sum_{I\in\LL} W_I\otimes V_{I^c},\qquad
       W_I\subseteq V_I,\quad\dim W_I\le r_I .
\end{equation}
Thus one decomposition uses summands of bounded matrix rank at
different cuts. The arithmetic issue is that even when $AZ$ is
integral, its individual summands may have unrelated denominators.

\begin{lemma}\label{lem:short}
Suppose $T=Z+G+E$ in a fixed format, $T$ and $AZ$ are integral,
$G\in M\Z$ entrywise, and $Z$ has a rational cover
\eqref{eq:cover}. For integers $A,b\ge1$, $M\ge2$, put
$B=\prod_{I\in\LL}(2^bD_I)$. If
\[
             B\|E\|_\infty<1,\qquad B\|T\|_\infty<M ,
\]
then $T$ has a rational cover on the same cuts with allowances
$r_I\log(AM)/b$.
\end{lemma}

\begin{proof}
Adjoin $S$ and all singleton leaves to the inclusion tree, setting
$W_I=0$ at added nodes. Children partition their parent. Write
$\Gamma_I=\Z^{D_I}$ and define recursively
\[
 J_I^-=\sum_{C\text{ child of }I} J_C\otimes V_{I\setminus C},
 \qquad J_I=J_I^-+W_I .
\]
The empty sum is zero. Each lattice $J_C\cap\Gamma_C$ is saturated
in $\Gamma_C$, since division by an integer within the ambient
lattice preserves membership in the rational subspace. Its basis
extends to an integral basis. In the product of these bases we have
\[
 J_I^-\cap\Gamma_I=
       \sum_C(J_C\cap\Gamma_C)\otimes\Gamma_{I\setminus C}.
\]
The quotient of $J_I\cap\Gamma_I$ by $J_I^-\cap\Gamma_I$ is free
of rank at most $r_I$ at a weighted node. Choose integral lifts of
a basis, with no size condition on the lifts.

At a leaf begin with the coordinate covectors. At any other node
begin with the products of the retained child lists. These independent
integer covectors kill $J_I^-\cap\Gamma_I$ modulo $AM$ by the lattice
identity. At an added node retain all of them. At a weighted node with
$p$ starting covectors, use every combination with coefficients in
$\{0,\ldots,2^b-1\}$. Some class of equal evaluations on the lifts
modulo $AM$ contains at least $2^{bp}(AM)^{-r_I}$ coefficient vectors.
Any affine subspace of dimension $v$ contains at most $2^{bv}$ such
vectors, by choosing $v$ coordinates giving an injective projection. Subtract one
representative and retain a basis chosen among the differences.
These kill $J_I\cap\Gamma_I$ modulo $AM$. The dimension lost relative
to the starting list is at most $r_I\log(AM)/b$. Since $p\le D_I$,
the bound on the $\ell^1$ norms grows by at most $2^bD_I$ times
the product of the child bounds.

At the root each retained $v$ has $\|v\|_1\le B$ and
$v(AZ)\in AM\Z$. Hence $v(T)-v(E)\in M\Z$. Integrality of $v(T)$
and $|v(E)|<1$ give $v(E)=0$, and then $|v(T)|<M$ gives $v(T)=0$.
Finally the annihilator of a product of covector spaces is the sum of
the extended child annihilators, as seen in adapted bases. Losing $h$
dimensions in the product adds a complement of dimension $h$ to that
annihilator. Recursion shows that the root annihilator gives precisely
a cover with the stated allowances.
\end{proof}

\begin{example}
Saturation matters even for two children of dimension two.
The child lines spanned by $(1,1)$ and $(1,-1)$ have extended sum
equal to the kernel of $\pi=(1,1,-1,-1)$ in row-major coordinates.
Add the parent line through $(1,-1,0,2)$. The covector $\pi$ kills
the indicated integral generators modulo two. The resulting rational
space is the whole block and $\pi$ takes the value $-1$ on its last
coordinate vector. Testing only the given generators would miss this
vector.
\end{example}

\section{Noncrossing upper quantum functionals}\label{sec:average}

For the moment work over $\C$ with orthonormal coordinate bases.
Let $\theta_I>0$ sum to one on $\LL$. For $\lambda\vdash n$, let
$P_{I,\lambda}$ be the isotypic projection for the irreducible
symmetric group representation $[\lambda]$ of dimension $d_\lambda$,
acting by permutations of the $n$ copies on $I$ only. These projections
have rational matrices by the central character formula and integrality
of symmetric group characters. They commute for disjoint sides. For
nested sides the smaller projection commutes with each simultaneous
permutation on the larger side by centrality.

Call $\act=(\lambda_I)_{I\in\LL}$ active for $T$ at $n$ if
$\bigl(\prod_I P_{I,\lambda_I}\bigr)T^{\otimes n}\ne0$. With $H$
the Shannon entropy in bits, set $F^\theta(0)=0$ and
\[
 \log F^\theta(T)=
      \sup_{n,\act\ {\rm active}}\sum_I\theta_I H(\lambda_I/n)
            \qquad(T\ne0).
\]
By \cite[Theorem 6.8]{VZ} this is an ordinary complex spectral point
and $F^\theta(T)\le\prod_I\rk_I(T)^{\theta_I}$, where $\rk_I$ denotes
matrix rank across the cut. For two sites we use $F^\theta=\rk$,
which is modular by \cite[Section 5]{ATG}. We use the following
argument for at least three sites.

\begin{theorem}\label{thm:mod}
The restriction of $F^\theta$ to rational tensors is modular.
\end{theorem}

The proof needs a lower bound on cover sizes independent of any
cancellation among the summands. For a fixed one-copy format set
$m_I(n)=(n+1)^{D_I^2}$. This bounds the sum of the multiplicities
in $V_I^{\otimes n}$. Indeed the sum of their squares is the commutant
dimension. A commuting matrix is constant on orbits of word pairs,
and the counts of the $D_I^2$ possible pairs of letters specify the
orbit. Write $p(n)=\prod_I m_I(n)$. Then for $T\ne0$
\begin{equation}\label{eq:poly}
 M_n(T)\le F^\theta(T)^n\le p(n)^2 M_n(T),
 \qquad M_n(T)=\max_{\act\ {\rm active}}\prod_I d_{\lambda_I}^{\theta_I}.
\end{equation}
For the first bound count standard tableaux by their row sets to get
$d_\lambda\le n!/\prod_i\lambda_i!\le 2^{nH(\lambda/n)}$.
For the second, the active components sum to the tensor power. There
are at most $p(n)$ of them and each has rank at most
$m_I(n)d_{\lambda_I}$ at cut $I$. Apply the rank bound to each
component and use the restriction from a direct sum to a sum.

\begin{lemma}\label{lem:avg}
Let a finite group act unitarily on an invariant orthogonal sum
$G\oplus B$, with all irreducibles in $G$ of dimension at least $d$.
Denote conjugation averaging by $\mathcal A$ and orthogonal projections
by $P$. If $\mathcal A(1-P_K)\le\delta\,1$ for a subspace $K$, then
\[
 \mathcal A(1_G-P_{G\cap K})\le(2+2\dim B/d)\delta\,1_G .
\]
Further intersection with the orthogonal complement of an $r$-dimensional
space increases this bound by at most $(r/d)1_G$.
\end{lemma}

\begin{proof}
A projection of rank $r$ inside $G$ has average of norm at most $r/d$.
Its top eigenspace is invariant and its trace is $r$. The missing
subspace in $G$ is $P_G K^\perp$. Choose an orthonormal basis $u_i$
of $K^\perp$ diagonalizing the compression of $P_G$, so the $P_Gu_i$
are mutually orthogonal. The span projection for those of squared
norm at least $1/2$ is bounded by $2P_G(1-P_K)P_G$. The remaining
vectors number at most
$2\tr(P_B(1-P_K))\le2\delta\dim B$, since $B$ is invariant. Average
the first bound and use the rank estimate on the remaining span.
The last intersection removes at most $r$ more directions.
\end{proof}

\begin{proposition}\label{prop:cover}
For any active tuple at $n$, every complex cover of $T^{\otimes n}$
with dimensions $r_I$ satisfies
\[
  1\le\left(\prod_{I\in\LL}(2+2m_I(n))\right)
                         \sum_{I\in\LL}\frac{r_I}{d_{\lambda_I}} .
\]
\end{proposition}

\begin{proof}
Use the completed inclusion tree of Lemma~\ref{lem:short}. Construct
invariant spaces $G_I$ from the leaves up. Start with the product of
the child spaces, or the full power space at a leaf. At $I\in\LL$
keep only isotypic components with dimension of the irreducible at
least $d_{\lambda_I}$. At an added node keep the whole product.
These thresholds are central projections on invariant products.
The root projection is their product, and the active component
survives every threshold. Thus the projection of $T^{\otimes n}$
onto $G_S$ is a nonzero invariant vector.

Now take $K_I$ to be $G_I$ intersected with the product of the child
$K_C$ and with $W_I^\perp$. At a leaf omit the child constraint.
Let $\delta_I$ bound the norm of the averaged projection onto the
missing directions in $G_I$. In the starting product this bound
before thresholding is $\sum_C\delta_C$, since
\[
 1-\bigotimes_C P_{K_C}\ \le\
       \sum_C 1\otimes(1_{G_C}-P_{K_C})\otimes1 .
\]
The omitted identities act on the other children. The same permutation
acts on every child in this average. The low part discarded at $I$
has dimension at most $m_I(n)d_{\lambda_I}$. Lemma~\ref{lem:avg}
therefore allows
\[
 \delta_I=(2+2m_I(n))\sum_C\delta_C+r_I/d_{\lambda_I}
\]
at a weighted node and just the sum at added nodes. Every vector in
$K_S$ is orthogonal to the cover. The projected invariant vector at
the root is consequently orthogonal to $K_S$ and all its translates.
The averaged missing projection has eigenvalue one, and expanding
the recursion gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mod}]
Assume $T\preceq_{\rm M}U$ with integral representatives. If $U=0$,
a nonzero coordinate of $T$ raised to power $n$ contradicts
\eqref{eq:order} for sufficiently large $c$. The case $T=0$ is
immediate. Otherwise suppose
$\log F^\theta(T)>\log F^\theta(U)+4\xi$ for some $\xi>0$.
At each large $n$ choose an active maximizing tuple for $T$ in
\eqref{eq:poly} and put $d_I=d_{\lambda_I}$. Each active tuple
$(\mu_I)_I$ for $U$ has some $d_{\mu_I}\le2^{-3\xi n}d_I$,
by comparing the weighted products in \eqref{eq:poly}. Assign that
component to one such cut. Taking the sums of their column spaces
gives a rational cover of $U^{\otimes n}$ with allowances
$P(n)2^{-3\xi n}d_I$ for a fixed polynomial $P$, by rationality and
the rank bounds above.

Choose $\eta=\xi$ and an integer
$c>\sum_I(1+\log D_I)+\log\max(1,\|T\|_\infty)$, using one-copy
target dimensions. The direct copies multiply the allowances by at
most $2^{\xi n}$, and local maps preserve the cover bounds. Since
the maps are dyadic of height $O(n)$, $Z_n$ has a common denominator
$A\le2^{O(n)}$. Apply Lemma~\ref{lem:short} with $b=n$,
$M=2^{cn}$ and block dimensions $D_I^n$. The two strict inequalities
hold by the choice of $c$. We obtain an exact cover of $T^{\otimes n}$
with allowances $O(P(n)2^{-2\xi n})d_I$, contradicting
Proposition~\ref{prop:cover} for large $n$.
\end{proof}

\section{The smallest shared-label profiles}\label{sec:tree}

For a spectral point write $w_\varphi(e)=\log\varphi(D_e(2))$.
A global label can be restricted to any subset by summing out
the unwanted legs. Hence $0\le w_\varphi(e)\le w_\varphi(S)=1$.
For every $q\ge1$,
\begin{equation}\label{eq:q}
            \log\varphi(D_e(q))=w_\varphi(e)\log q .
\end{equation}
Indeed $D_e(q)^{\otimes n}$ equals $D_e(q^n)$ after relabeling.
Compare its dimension with $2^{\lfloor n\log q\rfloor}$ and
$2^{\lceil n\log q\rceil}$ by coordinate projections, take logarithms,
and divide by $n$. This handles labels that omit some sites.

Write $\cuts$ for all bipartitions of $S$ separating two members of
$R$, and $v_b(e)$ for the indicator that $e$ meets both sides of $b$.
The edges of an admissible tree induce noncrossing cuts in $\cuts$.
Subdivide at all marks. Collecting lengths at identical splits gives
\[
 w_\T(e)=\sum_{b\in\cuts}\theta_b v_b(e),\qquad
               \theta_b\ge0,\quad\sum_b\theta_b=1 .
\]
Conversely, orient the positive sides of a noncrossing distribution
away from a fixed receiver. Make each side a vertex joined to its
smallest strict superset, using $S$ as the root, with edge length
equal to its weight. Place each mark at the smallest vertex containing
it. Every edge separates receivers and the hull formula follows.

\begin{proposition}\label{prop:flat}
Each such tree has $w_\T=w_{F^\theta}$. More generally, if for each
positive cut the nonzero singular values of a nonzero tensor $Y$
are equal on that cut, then
\[
                 \log F^\theta(Y)=\sum_I\theta_I\log\rk_I(Y).
\]
\end{proposition}
\begin{proof}
Normalize the squared Frobenius norm to one. At cut $I$ of rank $r_I$
the reduced matrix of $Y^{\otimes n}$, obtained by multiplying its
flattening by its adjoint, is a projection divided by $r_I^n$.
Consequently the total squared norm in sectors with
$d_\lambda<r_I^n2^{-\xi n}$ is at most $m_I(n)2^{-\xi n}$.
For any $\xi>0$ the sum of these bounds tends to zero. Commutation
therefore gives an active tuple above all thresholds for large $n$.
Use \eqref{eq:poly} and let $\xi$ decrease to zero. The reverse
inequality is the ordinary rank bound. On a binary label the rank
is two at a crossing cut and one elsewhere, with equal nonzero
singular values.
\end{proof}

For example, the indicator of a subgroup of a product of finite
abelian groups, or of a translate, has this singular value property.
At any cut each nonempty row support is a coset of the subgroup
supported only on the column side. These cosets are equal or disjoint.
Each distinct nonempty row occurs as many times as the size of the
subgroup supported only on the row side. After permutations the nonzero
blocks are all-ones rectangles of the same size.

\subsection{Removing the helpers}
The converse uses exact rational restrictions. First take nonnegative
integers $x_e$ and form $X=\bigotimes_e D_e(2)^{\otimes x_e}$.
Its underlying hypergraph has $x_e$ distinct copies of edge $e$.

\begin{lemma}\label{lem:distil}
For $a=\min_{b\in\cuts}\sum_e x_e v_b(e)$ one can obtain a label on
$R$ of log dimension at least $at^2-O(t+\log t)$ from $X^{\otimes t^2}$
by exact rational restriction. The constants may depend on the
hypergraph.
\end{lemma}
\begin{proof}
By \cite[Definitions 1.1--1.2 and Theorem 1.1]{BCKK}, at any helper
one can split off all incident hyperedges while preserving every
pairwise minimum cut between the other sites. For a merge of two
edges meeting only at the helper apply
$e_i\otimes e_j\mapsto\one_{\{i=j\}}e_i$ there. This retains the
helper on the union. A trim subsequently removes the helper from
an edge by $e_i\mapsto1$. Integer weights use distinct binary copies.
Singleton factors can be discarded by selecting a coordinate.
Repeat until only $R$ remains. The global minimum cut is $a$, since
the minimum of all receiver pair connectivities is unchanged.

Write $L$ for the remaining number of unit edges. For $a=0$ take the
trivial label. For $a=L>0$ every edge contains every receiver, by
considering singleton cuts. Otherwise, with $d=L-a>0$, use
\cite[Theorem 3]{VC} to choose $c_i\in\Z^d$, one per edge, orthogonal
for disjoint edges and independent on every set of at most $d$ edges.

Group $t^2$ independent bits on each edge into $t$ letters of size
$Q=2^t$. At position $h$ let $g_h=\sum_i c_i x_{ih}$, where the
letters lie in $\{0,\ldots,Q-1\}$. Each vector has at most
$(C Q)^d$ possible values for fixed $C$. Thus a single sequence of
values retains at least $2^{at^2-O(t)}$ words among $2^{Lt^2}$.
To enforce these values by independent local maps, expand
\[
                  \sum_{h=1}^t\left\|\sum_i c_i x_{ih}-g_h\right\|_2^2.
\]
Each nonzero cross term belongs to two edges with a common receiver.
Assign every term, including the constant, to one receiver seeing all
its variables. This writes the sum as local integer functions bounded
in magnitude by $O(tQ^2)$. Within the chosen words select the most
frequent joint list of their local values, losing $O(t+\log t)$ bits.

Project each local basis onto the inputs with the selected value.
Any word passing all these projections has sum of squares zero, so
it satisfies the prescribed equations. Each receiver sees at least
$a$ edges and therefore misses at most $d$ letters at each position.
The independence of the missing columns determines those letters
uniquely. Each receiver can thus relabel its surviving inputs by
the full word. This gives an exact diagonal, with all maps rational.
\end{proof}

By \eqref{eq:q}, applying $\varphi$ and taking the limit yields
\begin{equation}\label{eq:terminal}
  \sum_e x_e w_\varphi(e)\ge w_\varphi(R)
                 \min_{b\in\cuts}\sum_e x_e v_b(e)
            \qquad (x_e\ge0).
\end{equation}
Homogeneity and continuity extend the inequality to all real
nonnegative coefficients.

\subsection{Uncrossing and minimality}
Suppose $w_\varphi(R)>0$. The normalized vector
$y=w_\varphi/w_\varphi(R)$ dominates some convex combination of the
$v_b$, by \eqref{eq:terminal}. Indeed the convex hull plus the positive
orthant is closed, and a separating normal bounded below on it must
be nonnegative.

Among all combinations dominated by $y$ minimize the sum of the
coordinates indexed by pairs of sites. The feasible distributions
are compact. If two positive sides $A,B$ cross, orient them away
from one receiver. Put
\[
 I=A\cap B,\quad P=A\setminus B,\quad Q=B\setminus A,\quad
 O=S\setminus(A\cup B).
\]
All four sets are nonempty. Move equal mass $\gamma>0$ from each
of $A,B$ to each of $I,A\cup B$ when $I$ contains a receiver.
Otherwise move it to each of $P,Q$. All new cuts separate receivers.
Every coordinate is nonincreasing. Indeed as a function of a side $A$,
the crossing indicator is
\[
      \one_{\{A\cap e\ne\varnothing\}}+
      \one_{\{A^c\cap e\ne\varnothing\}}-1 .
\]
Each summand depending on $A$ is submodular by inspection, and
complementing $B$ gives the second replacement. The pair sum drops
by $2\gamma |P||Q|$ or $2\gamma |I||O|$, respectively, by counting
the pairs separated twice before the move and never afterwards.
This contradiction proves that an optimizing distribution defines
one tree. By Proposition~\ref{prop:flat} and Theorem~\ref{thm:mod}
its profile is attained in the modular spectrum with price one on $R$.

On a tree, the shortest cyclic tour through the marks of any subset
has length twice its hull length. Every hull edge must be crossed
twice, and a contour traversal attains the bound after shortcutting
repeated visits. Any two prescribed marks can be consecutive in a
shortest tour. Travel directly from one to the other and visit all
side branches and skipped marks on the return, including coincident
marks at zero cost. If one unit tree profile dominated another with
a strictly larger pair distance, choose such a shortest tour of the
full set for the larger profile with that pair consecutive. Its length
in the smaller profile would be less than two. Thus comparable unit
trees have equal pair distances, and the tour formula on each subset
gives equality everywhere. This proves the minimality assertion of
the Main Theorem.

\section{Capacity of a direct sum}\label{sec:capacity}

Let $\Delta(A)$ denote distributions on a finite set $A$. Put
$c_j(b)=\sum_e v_b(e)\log q_{je}$ and $H_a(p)=H(p)+\sum_jp_j\log a_j$.
The value of the tree minimum in \eqref{eq:main} is
\begin{align}
 C_R&=\min_{\theta\in\Delta(\cuts)}
             \log\sum_j a_j\,2^{\sum_b\theta_b c_j(b)}
             \label{eq:min}\\
    &=\max_{p\in\Delta(\{1,\ldots,l\})}
       \left(H_a(p)+\min_{b\in\cuts}\sum_jp_j c_j(b)\right).
             \label{eq:max}
\end{align}
The uncrossing argument just given applies to every convex combination
and can only decrease the objective in \eqref{eq:min}. To see the
second equality, write $f(\theta)$ for the first objective and
$g(p,\theta)=H_a(p)+\sum_{jb}p_j\theta_b c_j(b)$. For fixed $\theta$
the maximum of $g$ equals $f$, by the entropy identity with
$p_j$ proportional to $a_j2^{\sum_b\theta_b c_j(b)}$. At a minimizer
$\theta^*$ the resulting $p^*$ gives
$\partial_b f(\theta^*)=\sum_jp_j^*c_j(b)$. Nonnegative directional
derivatives towards every vertex imply that $\theta^*$ minimizes
$g(p^*,\cdot)$. This proves the saddle point identity.

A minimizing tree gives $F^\theta(U)=2^{C_R}$ and
$F^\theta(D_R(N))=N$, proving $\log N_n\le n C_R$.
In fact $C_R$ is the minimum of
$\log\varphi(U)/w_\varphi(R)$ over ordinary or modular points with
$w_\varphi(R)>0$. For $\alpha=w_\varphi(R)\in(0,1]$, the normalized
profile dominates a tree. By additivity, \eqref{eq:q}, and
$\sum_i t_i^\alpha\ge(\sum_i t_i)^\alpha$ for $t_i\ge0$, using
multiplicities as repeated terms, we get $\log\varphi(U)\ge\alpha C_R$.

For the reverse rate fix a rational $p$ and a large $k$ such that
$kp_j$ are integers. Retain the words in $U^{\otimes k}$ with these
counts. Local permutations identify all their tensor products. Hence
the block contains the separate global label of size
\[
                 B_k=\frac{k!}{\prod_j(kp_j)!}\prod_j a_j^{kp_j}.
\]
Each edge carries $\sum_j kp_j\log q_{je}$ bits, of which the integer
part can be retained by projection to a power of two. This loses at
most the number of edge types on any cut. Repeat the block $t^2$
times and use Lemma~\ref{lem:distil}, also restricting the global
identifier to $R$. For arbitrary $n$ take $t=\lfloor\sqrt{n/k}\rfloor$
and project the unused tail to a nonzero coordinate. At fixed $k$
we have $kt^2/n\to1$. Taking the lower limit gives
\[
 \liminf_n\frac{\log N_n}{n}\ \ge\
 \frac{\log B_k}{k}+\min_b\sum_j p_j c_j(b)-\frac{2^{|S|}}{k}.
\]
Let $k$ increase through the admissible multiples. Stirling's formula
gives $\log B_k/k\to H_a(p)$. Rational distributions are dense, so
\eqref{eq:max} finishes the proof of the Main Theorem.

\begin{corollary}\label{cor:selector}
For a fixed integer $d\ge1$, the least asymptotic rate of an extra label
$D_S(J_n)$ needed to supply $D_R(d^n)$ from $U^{\otimes n}$ is
\[
                     [\log d-C_R]_+=\max(0,\log d-C_R).
\]
This holds for exact rational restriction and for the modular test
\eqref{eq:order} with $T=D_R(d)$ and supply $D_S(J_n)\otimes U^{\otimes n}$:
a rate $r\ge0$ means that for every slack $\eta>0$ and exponent $c\ge1$,
all sufficiently large $n$ admit a decomposition \eqref{eq:order} in which
$Z_n$ is a restriction of $D_S(J_n)\otimes U^{\otimes n}$ (equivalently,
of at most $2^{(r+\eta)n}$ direct copies of $U^{\otimes n}$, with
$J_n\le 2^{(r+\eta)n}$) using the same dyadic height and error bounds
as in \eqref{eq:order}.
\end{corollary}
\begin{proof}
For the exact lower bound evaluate on a minimizing tree. For the
modular lower bound suppose $\log d>C_R+r+4\xi$ for some $\xi>0$.
In the proof of Theorem~\ref{thm:mod} the assigned components now
satisfy $d_{\mu_I}\le2^{-(r+3\xi)n}d_I$ on their chosen cuts.
With slack $\xi$ the copies again leave the factor $2^{-2\xi n}$,
giving the same contradiction. For two sites the identical cover
argument uses a single cut. In this case one can take $d_I=d^n$,
use the ordinary rank $2^{nC_R}$ of the supply power, and apply
Lemma~\ref{lem:short} directly to contradict the rank of the target.

Conversely, for every $\epsilon>0$ the construction above yields
a label of dimension $L_n\ge 2^{n(C_R-\epsilon)}$ for all sufficiently
large $n$. Each local map sends each basis vector to zero or a basis
vector. These maps satisfy the height condition. Give the extra
identifier to $R$ and take $J_n=\lceil d^n/L_n\rceil$. The combined
label can be truncated to the target with both errors zero. Taking
$\epsilon$ smaller than the desired slack proves feasibility.
\end{proof}

\subsection{A finite bound}
For a word $w\in\{1,\ldots,l\}^n$ choose a minimizing cut separately
and set
\[
 K_n=\sum_w\left(\prod_{h=1}^n a_{w_h}\right)
                      2^{\min_{b\in\cuts}\sum_{h=1}^n c_{w_h}(b)} .
\]

The first inequality in the next proposition follows the polynomial
ideal / slice-rank argument of Naslund~\cite[Lemma~11]{Nas}.

\begin{proposition}\label{prop:finite}
One has $N_n\le K_n\le 2^{nC_R}$ for every $n$.
\end{proposition}
\begin{proof}
The second inequality replaces the minimum in each word by the same
optimal weighted average from \eqref{eq:min} and then factors the sum.
For the first inequality, a word has matrix rank equal to the
indicated power of two across its chosen cut. After local restrictions
and contraction of helpers, a diagonal of size $N$ therefore splits
into $r\le K_n$ terms, each a product across some nontrivial receiver
cut.

Orient these cuts away from the last receiver. In the polynomial ring
$A$ on the variables $x_{hi}$ of the first $m-1$ receivers, the
away-side factors $g_j$ are homogeneous of degrees $u_j\ge1$.
The last-leg slices $a_i=\prod_{h<m}x_{hi}$ of the diagonal all
belong to the ideal $(g_1,\ldots,g_r)$. For Hilbert series at
$0<z<1$ this gives
\[
 H_A(z)\prod_j(1-z^{u_j})
 \le H_{A/(g)}(z)\le H_{A/(a)}(z)
 =H_A(z)(1-z^{m-1})^N .
\]
Indeed imposing a homogeneous relation of degree $u$ removes in
degree $j$ at most the previous dimension in degree $j-u$. The
last equality excludes multiples of each monomial on disjoint
variable blocks. Cancelling $H_A(z)$ and comparing orders of
vanishing as $z\uparrow1$ gives $r\ge N$.
\end{proof}

\begin{example}
For one helper $o$ and receivers $1,\ldots,m$ consider the spoke family
\begin{equation}\label{eq:spoke}
       U=\bigoplus_{i=1}^m D_{\{o,i\}}(2^u),\qquad u\ge1 .
\end{equation}
Every receiver cut crosses at least one spoke. Taking $p$ uniform in
\eqref{eq:max} and the equal star in \eqref{eq:min} yields
$C_R=\log m+u/m$. For $m=3,u=3$, the values $K_1,K_2,K_3$ are
$3,9,69$. At length three, six of the $27$ words use all spokes
and each contributes eight. A single fixed cut applied to the
one-copy sum would give minimum rank ten. For $n<m$ every word misses
a receiver, so $K_n=m^n$. Pinning each spoke to one letter retains
all identifiers and proves $N_n=m^n$ in this range.
\end{example}

\section{Comparison with a single Euclidean placement}\label{sec:geometry}

For a placement $x:S\to\R^k$ and a standard Gaussian $g$ define
\[
 W_x(e)=\sqrt{2\pi}\,\E\max_{i\in e}g\cdot x_i
       =\sqrt{\pi/2}\,\E\left(\max_{i\in e}g\cdot x_i
                                  -\min_{i\in e}g\cdot x_i\right).
\]
This normalization assigns a segment its length. For $D=W_x(S)$
and $W_x(R)>0$ the single-placement evaluation of \eqref{eq:supply}
uses the same placement for every summand. Define
\begin{equation}\label{eq:eu}
 C_k=\inf_x \frac{D}{W_x(R)}
      \log\sum_j a_j\,2^{\sum_e W_x(e)\log q_{je}/D},
\end{equation}
and let $C_\infty$ be the infimum over all finite dimensions. The
notation follows the mean-width evaluation of labels in \cite{ATG}.
We compare the explicit expression \eqref{eq:eu} with \eqref{eq:min}.

For any fixed placement, $W_x$ is a nonnegative combination of cut
indicators. In each projection the range of a subset is the sum of
the gaps between consecutive ordered marks that separate the subset.
Take expectations with the range normalization. The cuts separating
$R$ have total weight $W_x(R)$. In the entropy expression for the
numerator of \eqref{eq:eu},
\begin{equation}\label{eq:numerator}
           \max_p\left(D H_a(p)+
                    \sum_{j,e}p_j W_x(e)\log q_{je}\right),
\end{equation}
discard the remaining cuts and replace $D$ by $W_x(R)$. After division
by $W_x(R)$ this gives an admissible value in \eqref{eq:min}, proving
$C_k\ge C_R$.

\begin{theorem}\label{thm:dist}
For $k=1,2,\infty$ the supremum over \eqref{eq:supply} with $m$
receivers, arbitrary helpers and $C_R>0$ is
\[
          \sup\frac{C_k}{C_R}=\frac{m}{W_k(m)},
\]
where $W_k(m)$ is the largest width of $m$ points in the unit ball.
Writing $Z_i$ for independent standard normal variables, one has
\begin{align*}
 W_1(m)&=2,\qquad W_2(m)=m\sin(\pi/m),\\
 W_\infty(m)&=\sqrt{\frac{2\pi m}{m-1}}\,\E\max_{1\le i\le m} Z_i .
\end{align*}
\end{theorem}

\begin{proof}
On the line use the two endpoints. In the plane the width is half
the perimeter of the convex hull, counting a segment twice in the
perimeter. Indeed the sum of absolute projected differences around
a convex polygon equals twice its projected range in each direction.
The Gaussian definition is convex in each mark separately, so each
can be moved to the unit circle without decreasing the width. In
circular order the half-perimeter is the sum of the sines of the
half-angle gaps. Concavity gives the stated maximum at a regular
polygon. For unrestricted dimension apply
\cite[Corollary 2.7, equation (17)]{Mulgund} to the Gram matrix of
the points. Its diagonal entries are at most one. Equality is realized
by the unit simplex vertices
$v_i=\sqrt{m/(m-1)}(e_i-\mathbf1/m)$ in $\R^m$.

Choose a minimizing tree of length one. We will place it so that
\begin{equation}\label{eq:place}
        W_x(e)\le w_\T(e)\ \text{for all }e,\qquad
        W_x(R)\ge W_k(m)/m .
\end{equation}
It suffices for the first inequality to map each edge to a segment
of at most its original length. Each projected range is then bounded
by the sum of absolute projected increments along the corresponding
hull. For the line, a contour tour of the receivers has $m$ jumps
and length two. Choose a path between two receivers of distance at
least $2/m$, and project every point to its nearest point on the path.
This projection fixes the path and collapses each off-path branch.

For the other two cases root the tree at a receiver. Write $I_b$
for the receivers beyond an edge $b$ of length $\ell_b$. These are
nonempty proper sets. A depth-first order of receiver marks makes
each an interval, allowing marks at internal vertices. Partition the
Gaussian space into events $A_1,\ldots,A_m$, one for each receiver,
and put
\[
 z_i=\sqrt{2\pi}\,\E[g\one_{A_i}],\qquad z(I)=\sum_{i\in I}z_i .
\]
Starting at the origin, map edge $b$ to an increment of length
$\ell_b$ in the direction $z(I_b)$, using any direction if zero.
Choosing the indicated receiver in each event gives
\[
 W_x(R)\ge\sum_i x_i\cdot z_i
                  =\sum_b\ell_b\|z(I_b)\|_2 .
\]
In the plane take equal angular sectors in traversal order. A sector
of angle $2\alpha$ has vector norm $\sin\alpha$, by integrating the
unit direction over the sector and using $\E\|g\|_2=\sqrt{\pi/2}$.
Thus each proper interval yields at least $\sin(\pi/m)$.

In $\R^m$ take $A_i$ to be the event that coordinate $i$ is the largest,
resolving ties arbitrarily. Symmetry makes $z_i$ a common scalar
multiple of $v_i$, since the mean coordinate is independent of the
ordering and has zero expectation. Summing $v_i\cdot z_i$ gives
$W_\infty(m)$ by the maximizing rule. Hence
\[
       \|z(I)\|_2=\frac{W_\infty(m)}{m}
                    \sqrt{\frac{|I|(m-|I|)}{m-1}}
\]
for every nonempty proper $I$. This proves \eqref{eq:place}.
In particular $D\le1$. The numerator \eqref{eq:numerator} is
nondecreasing in every width and in $D$, so it is at most the tree
optimum $C_R$. The asserted upper bound follows.

For sharpness use \eqref{eq:spoke}. At any placement let
$r=\max_i\|x_i-x_o\|_2>0$. The largest summand gives numerator at
least $ur$, and the receiver width is at most $r W_k(m)$. Therefore
\[
                 \frac{C_k}{C_R}\ge
            \frac{u}{W_k(m)(\log m+u/m)} .
\]
Let the positive integer $u$ tend to infinity.
\end{proof}

\subsection{Growth and a family without helpers}
The unrestricted ratio is asymptotic to $m/(2\sqrt{\pi\ln m})$.
Indeed, for independent standard normals, Jensen's inequality applied
to the exponential of their maximum gives
\[
      \E\max_i Z_i\le\inf_{\lambda>0}
                  \left(\frac{\ln m}{\lambda}+\frac{\lambda}{2}\right)
                      =\sqrt{2\ln m}.
\]
For any fixed $0<\delta<1$ put $t=(1-\delta)\sqrt{2\ln m}$.
The probability of $[t,t+1/t]$ is at least $\phi(t+1/t)/t$, where
$\phi$ is the standard normal density. Its product with $m$ diverges,
so the maximum exceeds $t$ with probability tending to one. Its
negative part has bounded expectation by comparison with $Z_1$.
Letting $\delta$ tend to zero proves the asymptotic formula.

An unbounded ratio already occurs with $S=R$. Use one summand for
each unordered pair, carrying $u$ bits on that pair alone. Every
nontrivial cut separates at least $m-1$ pairs, so the uniform
distribution on pairs and the unit star with $m$ equal arms give
\[
                  C_R=\log\binom m2+2u/m .
\]
Normalize the receiver width to one and let $d$ be the diameter.
Translate one mark to the origin. The Gaussian projections then
have variances at most $d^2$, so the exponential estimate above,
which needs only the marginal moment bounds, gives
$1\le 2d\sqrt{\pi\ln m}$. The most distant pair alone contributes a lower bound of $ud$ on
the placement cost. It follows that $C_\infty$ is at least
$u/(2\sqrt{\pi\ln m})$. Choosing $u=m^2$ shows that the ratio
diverges. At $m=4096$, $u=65536$, the lower bound is above
$6300$ while the tree value is below $55$, using
$\ln 4096<8.4$ and $\pi<22/7$.

\section{The first factor above one hundred}\label{sec:num}

The line threshold is $201$. The planar threshold is $315$ by
$\pi/315<1/100$ and
$\pi/314-(\pi/314)^3/6>1/100$. In unrestricted dimension it is
$797$. The following enclosures give the finite comparisons.

\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Receivers & Lower bound for $W_\infty(m)$ & Upper bound for $W_\infty(m)$\\
\midrule
796 & 7.964360 & 7.964372\\
797 & 7.965274 & 7.965287\\
1024 & 8.146102 & 8.146114\\
\bottomrule
\end{tabular}
\end{center}

For completeness let $\Phi,\phi$ denote the standard normal
distribution function and density. Integration of the two tails gives
\begin{equation}\label{eq:tail}
 \E\max_i Z_i=\int_0^\infty f_m(t)\,dt,\qquad
 f_m(t)=1-\Phi(t)^m-(1-\Phi(t))^m .
\end{equation}
At each $t$ the integrand is concave in $m$ and $f_3/3=f_2/2$.
Successive differences show by induction that $f_m/m$ is
nonincreasing for integer $m\ge2$. The additional factor
$\sqrt{m/(m-1)}$ decreases, so the ratio in Theorem~\ref{thm:dist}
increases. The table separates the two adjacent cases from $100$.
At $m=797$ a finite witness is $u=2^{24}$ in \eqref{eq:spoke}, using
$\log 797<10$ in the last bound of the proof. At $m=1024$ and
$u=65536$ the exact rate is $74$ bits per power, while the best
single Euclidean evaluation exceeds $8045$ bits. For $d=2^{8000}$,
Corollary~\ref{cor:selector} therefore requires $7926$ extra bits per
power despite the apparent surplus in every Euclidean placement.

\subsection{Enclosure details}
The table uses only integer arithmetic. Apply the trapezoid rule on
$[0,8]$ with mesh $h=2^{-10}$. The omitted tail is at most
$m\phi(8)<m2^{-40}$, since $f_m(t)\le m(1-\Phi(t))$. On the interval
the quadrature error is at most
\[
         \frac{h^2}{8}\int_0^8 |f_m''(t)|\,dt\le 19h^2/8 .
\]
The first bound integrates the interpolation error on each cell with
kernel $(t-a)(a+h-t)/2$. For the second, $-f_m'$ is the difference
of $m\phi\Phi^{m-1}$ and $m\phi(1-\Phi)^{m-1}$. The latter decreases
from a value at most one. The former is unimodal since its logarithmic
derivative $-t+(m-1)\phi/\Phi$ decreases. Its maximum is at most nine
by $m(1-\Phi)\Phi^{m-1}\le1$ and
$\phi(t)\le(t+1)(1-\Phi(t))$ for $t\ge0$. For the last inequality
differentiate $1-\Phi(t)-\phi(t)/(t+1)$, which decreases to zero.
The total variation is therefore at most $18+1$.

For the node enclosures use scale $S_0=2^{156}$. At node $x$ put
$V_0=S_0$ and $V_j=\lfloor V_{j-1}x^2/(2j)\rfloor$ through $j=192$.
An approximation in scaled units to
$\int_0^x e^{-t^2/2}\,dt$ is
\[
                   x\sum_{j=0}^{192}(-1)^j
                             \lfloor V_j/(2j+1)\rfloor .
\]
Each $V_j$ differs from $S_0(x^2/2)^j/j!$ by at most $e^{32}<3^{32}$
units, since the errors propagate through products of consecutive
divisors. The Taylor remainder before integration is bounded by
$S_0\,32^{193}/193!<1$. Thus $8(193(3^{32}+1)+1)$ units on each
side suffice before rounding outwards. Enclose $\pi$ by the first
48 terms of each alternating series in
$16\arctan(1/5)-4\arctan(1/239)$ with the next term as error.
Integer square roots then bound the density normalizer and the final
prefactor. Use outward rounding at each multiplication in binary
exponentiation in \eqref{eq:tail}. As checks, the same computation
contains the values $2$ and $3\sqrt3/2$ for $m=2,3$.

The comparison concerns one placement applied to the entire direct
sum. Reoptimizing after separating words by type changes the
expression. The exact extraction rate is asymptotic, and the modular
argument requires arbitrary prescribed accuracy exponents. Neither
gives a finite-error estimate at a fixed modulus.

\subsection*{Use of AI tools}
OpenAI Codex was used extensively in developing the mathematical
arguments, drafting and revising the text, and writing the accompanying
exact-arithmetic verification script \texttt{anc/verify.py} (Python
standard library only). Version~1.0 was first released on GitHub
(\href{https://github.com/nfz/math/tree/cb4f231/papers/atg-trees}{nfz/math},
December~27, 2026; repository concept DOI
\href{https://doi.org/10.5281/zenodo.25680005}{10.5281/zenodo.25680005}).
No formal proof assistant was used, and no independent human peer review
is claimed.

\end{document}